\documentclass[12pt]{article}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.12in,top=1.38in,headheight=16pt,headsep=22pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18314B}
\definecolor{accent}{HTML}{633E7B}
\usepackage[linkcolor=accent,citecolor=accent,urlcolor=accent,colorlinks=true]{hyperref}
\hypersetup{pdftitle={Marked transitions in circular words},pdfauthor={Jaden Wong},pdfsubject={A determinant for mixed binomial moments at fixed content}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}

\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{accent}{\textbf{#1}}\enspace}

\newcommand{\E}{\mathbb E}

\selectfont
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\scshape Enumerative combinatorics}\par
\vspace{.8em}
\noindent{\color{ink}\huge\bfseries Marked transitions\\in circular words\par}
\vspace{.55em}
\noindent{\Large A determinant for mixed binomial moments at fixed content\par}
\vspace{.9em}
\noindent Contributed by Jaden Wong \hfill {\small MSC 2020 \enspace 05A15}\par
\vspace{.6em}
{\color{accent}\hrule height 1pt}

\begin{abstract}
Arrange labeled objects of prescribed colors in one uniformly random directed cycle. We compute the mixed binomial moments of the color transition counts by placing marked edges before completing the cycle. A determinant of order the number of colors gives exactly the probability that the placement is acyclic. Its expansion follows from a sign reversal on markings that revisit a color. For a completely marked cycle a one-edge deletion recovers the missing coefficient. The moment ratios give a sequential rule for exposing edge types in random order without storing the labeled cycle. For the table pairing starts and ends of the exposed paths, every conditional expected minor equals the corresponding minor of the conditional mean. We prove this by testing which additional edges close cycles. We also obtain a support criterion and an exact distribution for a three-color statistic.
\end{abstract}

\section{An observation made out of order}

Suppose a circular arrangement has three amber objects, two blue ones and two crimson ones. An observer samples directed adjacencies without replacement, reporting only the colors of the endpoints. After seeing an amber-to-blue edge and a blue-to-crimson edge, the observer asks for the probability that the next edge goes from crimson to amber. These two observations may belong to a single path or to disjoint paths. The answer has to average over both possibilities with the correct weights.

A complete transition table records the number of edges of each ordered color pair. Classical enumeration relates such tables to Euler circuits, directed spanning trees and Markov types \cite{best,whittle,types}. A partial observation has a different combinatorial feature. The marked edges cannot contain \emph{any} closed directed component until the last edge has been exposed. We compute the cost of this constraint directly, obtaining a formula that only requires the matrix of observed counts and the initial multiplicities.

\lead{Related work and the question here}
Whittle \cite{whittle} studies transition totals in Markov chains, including expressions related to factorial moments. Cyclic pattern enumeration with a marked beginning is treated by Edlin and Zeilberger \cite{cyclic}. In a different generating-function formulation, Tuite \cite[Section 4]{tuite} treats partial permutations with separate weights for open endpoints. Our sampling law fixes all color counts and requires a single cycle. We ask how the path endpoints are paired when only a table of marked edge types has been revealed. Section~\ref{minors} shows that the resulting dependent endpoint table is determinant preserving in the sense of Derezi\'nski, Liang and Mahoney \cite[Section 4]{preserve}. This term means that taking any square minor commutes with expectation.

\lead{Sampling convention}
There are $h$ colors and $n_i>0$ distinguishable objects of color $i$. Put $n=\sum_i n_i$ and $D=\operatorname{diag}(n_1,\ldots,n_h)$. Choose uniformly one of the $(n-1)!$ permutations of the objects consisting of a single cycle. Read its arcs in the successor direction and put
\[
          T_{ij}=\#\{\text{arcs from color }i\text{ to color }j\}.
\]
For $n=1$ the unique arc is a loop. The row and column sums of $T$ are both $(n_1,\ldots,n_h)$. Equivalently, one can take a uniform linear word of the given content and count its wraparound transition. A uniform labeled linear order induces the uniform cycle, and each color word has $\prod_i n_i!$ labelings. Uniformity over unrooted color necklaces would give different weights when words have rotational symmetry.

\lead{The coefficients}
For any nonnegative integral $h$ by $h$ matrix $M=(m_{ij})$ let
\[
  e=\sum_{ij}m_{ij},\qquad r_i=\sum_jm_{ij},\qquad c_i=\sum_jm_{ji}.
\]
Use $(a)_b=a(a-1)\cdots(a-b+1)$ for falling factorials with $(a)_0=1$. Define
\begin{equation}\label{moment}
        B(M)=\E\prod_{ij}\binom{T_{ij}}{m_{ij}} .
\end{equation}
This is the expected number of ways to mark edges with prescribed type counts. Multiplying by $\prod_{ij}m_{ij}!$ gives the corresponding mixed falling factorial moment. Whenever a required margin exceeds $n_i$, put $B(M)=0$.

\section{The partial table formula}

\begin{thm}\label{main}
Assume $r_i,c_i\le n_i$ for all $i$. If $e<n$ then
\begin{equation}\label{formula}
 B(M)=
 \frac{(n-e-1)!}{(n-1)!}
 \frac{\prod_i(n_i)_{r_i}(n_i)_{c_i}}{\prod_{ij}m_{ij}!}
 \frac{\det(D-M)}{\det D}.
\end{equation}
If $e=n$, choose any positive entry $m_{ij}$. With $E_{ij}$ the matrix unit,
\begin{equation}\label{boundary}
       B(M)=\Pr(T=M)=\frac{B(M-E_{ij})}{m_{ij}} .
\end{equation}
\end{thm}

The determinant in \eqref{formula} has a probability interpretation, even for an unbalanced partial table. We prove that interpretation first. The factor involving factorials will then come from completing a system of directed paths.

\subsection{Placing colored tokens}

Give each of the $m_{ij}$ proposed edges of type $ij$ its own name. Each edge has one tail token of color $i$ and one head token of color $j$. For each color inject its tail tokens into the objects of that color, and independently inject its head tokens into the same objects. Use independent uniform injections throughout. Heads and tails may occupy the same object. There are
\[
                        \prod_i(n_i)_{r_i}(n_i)_{c_i}
\]
placements. Every resulting directed graph on objects has both indegree and outdegree at most one. A component is an isolated object, a directed path or a directed cycle. A loop on a single object counts as a cycle.

\begin{lem}[Cycle exclusion]\label{exclude}
For this placement, the probability of having no directed cycle is
\[
                       \det(I-D^{-1}M).
\]
\end{lem}
\begin{proof}
Fix one placement. Write $\mathcal C$ for its set of cycle components. The indicator of acyclicity is
\[
                     \sum_{\mathcal J\subseteq\mathcal C}(-1)^{|\mathcal J|}.
\]
We take expectations by grouping the terms according to the union $S$ of the named edges in the chosen components. A possible group requires as many selected heads as selected tails at each color. Call that common number $d_i$.

For a fixed balanced $S$, describe a wiring by pairing its incoming heads to its outgoing tails bijectively at each color. Following the edge paired to the current head gives a permutation $\sigma$ of $S$. The wiring asks that every paired head and tail occupy the same object. Once the tail placements are fixed, this prescribes $d_i$ distinct head positions at color $i$. Its probability is
\[
                          \prod_i (n_i)_{d_i}^{-1}.
\]
Other unselected tokens impose no further restrictions because a uniform injection restricted to specified tokens is again a uniform injection. If the event occurs, the cycles of $\sigma$ are actual components. The degree constraints prevent an outside edge from entering or leaving them.

Let $\kappa(\sigma)$ count the cycles of $\sigma$. Each wiring contributes the preceding probability times
\[
             (-1)^{\kappa(\sigma)}
                    =(-1)^{|S|}\operatorname{sgn}(\sigma).
\]
If any $d_i\ge2$, order the colors and the named heads in advance. At the first such color interchange the tails assigned to the first two selected heads. This is a fixed-point-free involution on wirings of the same $S$. It preserves probability and reverses the permutation sign. The entire group cancels.

The remaining $S$ use each active color once as a tail and once as a head. They amount to a subset $J$ of colors, a permutation $\tau$ of $J$, and a choice of one named edge from $i$ to $\tau(i)$ for each $i\in J$. The wiring is unique. Summing all remaining terms gives
\[
 \sum_{J\subseteq\{1,\ldots,h\}}(-1)^{|J|}
 \sum_{\tau\in\mathfrak S_J}\operatorname{sgn}(\tau)
                \prod_{i\in J}\frac{m_{i,\tau(i)}}{n_i}.
\]
Expanding the determinant by choosing either the identity or the matrix term in each row gives exactly this expression. The empty subset contributes one.
\end{proof}

A naive cycle exclusion that forbids revisiting a color would remove valid paths. The cancellation above concerns a signed expansion of an indicator. A path can visit a color many times, as long as it uses distinct objects at those visits.

\subsection{Completing the cycle}

For $e<n$ any cycle component in the marked graph prevents completion to one cycle on all objects. Conversely, in an acyclic placement there are $n-e$ path components, counting isolated objects. Each has a specified start and end. Connecting the ends to the starts in a cyclic order completes the graph uniquely, so there are $(n-e-1)!$ completions. This also works for a single remaining path, whose end joins its own start.

A completed cycle with a designated set of marked edges is counted $\prod_{ij}m_{ij}!$ times by the naming convention. Divide the number of placements times the acyclic probability times the completion count by this factor and by $(n-1)!$. The result is \eqref{formula}, proving the first assertion of Theorem~\ref{main}.

For $e=n$, $M$ has all the required margins. In a cycle contributing to $B(M-E_{ij})$, the difference $T-(M-E_{ij})$ is nonnegative, has total one and has its unique deficient row and column at $i$ and $j$. It must be $E_{ij}$. On this event the binomial product is $m_{ij}$, which proves \eqref{boundary}. This argument also handles the one-object cycle.

\section{Support and the complete table}

The determinant test recognizes feasible partial observations without enumerating paths. Call color $i$ deficient if $r_i<n_i$. Draw an arrow $i\to j$ for every $m_{ij}>0$. A path of length zero is permitted when testing reachability.

\begin{prop}\label{support}
For $e<n$ and feasible margins, $B(M)>0$ exactly when every color can reach a deficient color.
\end{prop}
\begin{proof}
Put $P=D^{-1}M$. Its row sums are at most one. If a color cannot reach a deficient color, the set of all colors reachable from it is closed and the corresponding diagonal block of $P$ has row sums one. Ordering this block last yields a block triangular matrix with eigenvalue one. Hence $\det(I-P)=0$.

Otherwise view $P$ as a transition matrix with missing row mass sent to an absorbing outside state. From each color there is a positive probability to escape within $h$ steps by following a simple path to a deficient color and then exiting. The minimum of these finitely many probabilities is some $\delta>0$. Every row sum of $P^h$ is at most $1-\delta$. If $Pv=v$ for a nonzero vector, the largest absolute coordinate of $P^h v$ would be strictly smaller than that of $v$, a contradiction. Thus $I-P$ is nonsingular and its determinant is positive by Lemma~\ref{exclude}. The other factors in \eqref{formula} are positive.
\end{proof}

For $e=n$, write $L=D-M$ and let $C_{ij}(L)$ denote the signed cofactor in row $i$, column $j$, using the empty determinant one. Both row and column sums of $L$ vanish. Linearity in one entry gives
\[
     \det(D-M+E_{ij})=\det L+C_{ij}(L)=C_{ij}(L).
\]
In the partial formula only one row and one column lose one mark. At a positive integer $a$, $(a)_{a-1}=(a)_a=a!$. Thus \eqref{boundary} simplifies to
\begin{equation}\label{complete}
 \Pr(T=M)=\frac{C_{ij}(L)}{(n-1)!}
          \frac{\prod_i n_i!(n_i-1)!}{\prod_{u,v}m_{uv}!}.
\end{equation}
All cofactors are equal. Indeed if the rank is below $h-1$, all vanish. Otherwise the left and right kernels are both spanned by the all-ones vector, so the adjugate is a constant matrix. This is the familiar tree factor for balanced transition tables. The calculation links the partial formula to Euler tour enumeration \cite{best} and the cofactor method for transition totals \cite{whittle}. The full-table count itself is classical.

\section{Exposing the types in random order}

Now take a uniform independent ordering of the cycle's $n$ edges and reveal only their color pairs, one at a time. Let $M_e$ count the first $e$ reported types. Conditional on $T$, the exposed unordered set is uniform among the $\binom ne$ choices. Therefore
\[
                    \Pr(M_e=M)=\frac{B(M)}{\binom ne}.
\]
Given $M_e$, the actual order of its reports is uniform over orderings of that multiset and conveys no extra information about $T$. In particular the count process is a time-inhomogeneous Markov chain.

\begin{thm}[Next report]\label{next}
Suppose $B(M)>0$ and $s=n-e\ge2$. Put $L=D-M$. The probability that the next type is $ij$, conditional on the observed report history with counts $M$, is
\begin{equation}\label{kernel}
 K_{ij}(M)=\frac{(n_i-r_i)(n_j-c_j)}{s(s-1)}
                         \bigl(1-(L^{-1})_{ji}\bigr).
\end{equation}
For $s=1$, the missing row and column specify the remaining edge uniquely.
\end{thm}
\begin{proof}
Counting one extra marked edge of type $ij$ gives
\[
 K_{ij}(M)=\frac{(m_{ij}+1)B(M+E_{ij})}{sB(M)}.
\]
Indeed, for each realized table the required binomial identity is
$(t-m)\binom tm=(m+1)\binom t{m+1}$. If either residual margin is zero the answer is zero. Otherwise apply \eqref{formula} twice. The factorial of the number of paths contributes $1/(s-1)$ and the two injections give the residual margins. Finally the determinant ratio is
\[
       \frac{\det(L-E_{ij})}{\det L}
                 =1-\frac{C_{ij}(L)}{\det L}
                 =1-(L^{-1})_{ji}.
\]
The support assumption ensures invertibility. This yields \eqref{kernel}.
\end{proof}

As a check, let $a$ and $b$ be the column vectors of unused row and column counts. Then $a=L\mathbf1$, $b=L^{\mathsf T}\mathbf1$ and both sum to $s$. Summing \eqref{kernel} over $j$ uses $b^{\mathsf T}L^{-1}=\mathbf1^{\mathsf T}$ and gives $a_i/s$. The column marginal similarly equals $b_j/s$. Consequently the kernel is normalized. Its nonnegativity follows from the preceding counting argument, including in states with zero residual margins.

\subsection{Which endpoints share a path?}

A second interpretation of the inverse entry explains the correction term. Condition on the reported counts. In the exposed path system let $Y_{ij}$ be the number of paths whose end has color $i$ and whose start has color $j$. Isolated objects are paths with identical endpoints. There are $a_i b_j$ ordered ways to choose such an end and such a start, of which $Y_{ij}$ belong to the same path.

Given the actual marked edges, completions on the $s$ paths are uniform. Each end joins any one of the other $s-1$ starts with probability $1/(s-1)$, and each new connection is equally likely to be the next report. Therefore
\[
      K_{ij}(M)=\frac{a_i b_j-\E(Y_{ij}\mid M_e=M)}{s(s-1)} .
\]
Comparison gives the endpoint law
\begin{equation}\label{paths}
         \E(Y_{ij}\mid M_e=M)=a_i b_j(L^{-1})_{ji}.
\end{equation}
In particular when $a_i b_j>0$, the inverse entry is a probability. It describes the chance that a uniformly chosen available end and independently chosen available start of the indicated colors lie on the same path. For $s=1$ one may instead use the single path directly.

\subsection{An exact example}

Return to the opening question and order the colors as amber, blue, crimson. The observations give
\[
  L=\begin{pmatrix}3&-1&0\\0&2&-1\\0&0&2\end{pmatrix},
  \qquad
  L^{-1}=\begin{pmatrix}1/3&1/6&1/12\\0&1/2&1/4\\0&0&1/2\end{pmatrix}.
\]
There are two free crimson ends and three free amber starts, with five paths in total. The expected number of paths starting in amber and ending in crimson is $6/12=1/2$. Such a path exists precisely when the two reports share a blue object. The next report goes from crimson to amber with probability
\[
                      \frac{6}{5\cdot4}\left(1-\frac1{12}\right)
                           =\frac{11}{40}.
\]
If both reported edges were known to meet, the conditional probability would be $5/20$. If known to be disjoint, it would be $6/20$. The count-based answer averages these alternatives.

\section{Signed pairings of several paths}\label{minors}

The single-path law suggests a question about more than one path. For example, given two end colors and two start colors, how much more often does one pairing occur than the crossed pairing? Conditional on the reports, the actual endpoints can be strongly dependent. Yet for the signed difference we can work entirely with the matrix of first moments.

Fix a reachable $M$ with $s=n-e\ge1$. Write $\E_M$ for expectation given $M_e=M$. Set $Q=(D-M)^{-1}$ and define
\[
           H_{ij}=a_i b_j Q_{ji}.
\]
For any matrix $Z$, let $Z_{I,J}$ be the submatrix with ordered row list $I$ and ordered column list $J$.

\begin{thm}[Endpoint minors]\label{minor}
Let $I=(i_1,\ldots,i_k)$ and $J=(j_1,\ldots,j_k)$ each have distinct entries. The lists may overlap. For the random endpoint table $Y$,
\begin{equation}\label{signed}
     \E_M\det Y_{I,J}=\det H_{I,J}
              =\left(\prod_{\ell=1}^k a_{i_\ell}b_{j_\ell}\right)
                 \det Q_{J,I}.
\end{equation}
In particular $\E_M Y=H$ even when $s=1$.
\end{thm}

For $k=2$ this identity says that the covariance of $Y_{i_1 j_1}$ with $Y_{i_2 j_2}$ equals that of $Y_{i_1 j_2}$ with $Y_{i_2 j_1}$. The common covariance can be nonzero. We prove the theorem by closing chosen ends to chosen starts and testing for cycles.

\subsection{Two ways to add named edges}

If any specified end or start count is zero, the corresponding row or column on each side vanishes. Otherwise there are at least $k$ paths. Independently choose a uniform available end of color $i_\ell$ and a uniform available start of color $j_\ell$ for each $\ell$. Distinctness within each list guarantees distinct choices on each side. An end and a start may coincide on an isolated object.

Define $W_{uv}$ to be one if the chosen start of color $j_u$ and chosen end of color $i_v$ belong to the same exposed path, and zero otherwise. Each row or column has at most one unit entry. Conditional on the path system,
\begin{equation}\label{sample}
   \E(\det W\mid\text{paths, reports})
       =\frac{\det Y_{I,J}}{\prod_\ell a_{i_\ell}b_{j_\ell}} .
\end{equation}
Indeed, for each term of the permutation expansion of $\det W$, every sampled end and start occurs in exactly one factor. The corresponding pairs of choices are independent conditional on the paths. The expectation of that product is the product of the corresponding fractions from $Y^{\mathsf T}$. This calculation uses disjoint sets of random choices within one permutation term. Entries of $W$ taken indiscriminately need not be independent.

For $S\subseteq\{1,\ldots,k\}$ join each sampled end with index $\ell\in S$ to the sampled start of the same index, directing the new arrow from end to start. Following a new arrow and then its exposed path leads to another chosen end or stops. A cycle appears precisely when the partial permutation $W_{S,S}$ contains a directed cycle. This gives
\[
 \mathbf1_{\{\text{augmented graph acyclic}\}}
                      =\det(\mathrm{Id}-W_{S,S}).
\]
In the absence of cycles one can order the indices along paths to make the matrix strictly triangular. A cycle instead gives an invariant vector supported on that cycle, since no other row can point into it.

We now compute the same event using unconditioned placements from Lemma~\ref{exclude}. Name the old marks of each type uniformly. Given $M$, their placement is uniform among acyclic injections. To see this, each acyclic injection has exactly $(s-1)!$ cycle completions and the naming and reporting multiplicities depend only on $M$. Sample an enlarged injection before imposing acyclicity, adding the named arrows indexed by $S$. Its restriction to the old tokens is uniform, and the remaining tokens sample precisely the available ends and starts described above. Acyclicity for the enlarged injection implies acyclicity for the old one. Taking the ratio of their probabilities gives
\begin{align*}
 \E_M\det(\mathrm{Id}-W_{S,S})
   &=\frac{\det(L-\sum_{\ell\in S} E_{i_\ell j_\ell})}{\det L}\\
   &=\det\bigl(\mathrm{Id}-(Q_{J,I})_{S,S}\bigr).
\end{align*}
For the second equality factor out $L$ and use $\det(\mathrm{Id}-UV)=\det(\mathrm{Id}-VU)$ with the coordinate columns of the two lists. This identity follows by block elimination on the matrix with identity diagonal blocks and off-diagonal blocks $U,V$. Even if $|S|=s$, the cycle exclusion lemma applies. Both probabilities of avoiding a cycle after all paths have been closed are zero.

\subsection{Recovering the minor}

For any square matrix $Z$ the principal-minor expansion reads
\[
 \det(\mathrm{Id}-Z_{S,S})
       =\sum_{A\subseteq S}(-1)^{|A|}\det Z_{A,A}.
\]
The term for the empty set is one. Apply this equality to the two matrices in the preceding display. Induction on $|S|$ cancels the terms for all proper subsets on the two sides, leaving
\[
        \E_M\det W_{S,S}=\det (Q_{J,I})_{S,S}.
\]
Taking $S$ to be the entire index set and using \eqref{sample} proves Theorem~\ref{minor}. The case of the empty lists follows from the empty determinant convention.

\lead{A cancellation that can be observed}
Return to the two reports $12,23$ with content $(3,2,2)$. Take $I=(2,3)$ and $J=(1,2)$. When the marks meet, there is a path from color one to color three and an isolated blue object. When they do not meet, they make a path from one to two and another from two to three. Respectively the submatrices of $Y$ are
\[
          \begin{pmatrix}0&1\\1&0\end{pmatrix}
          \quad\text{and}\quad
          \begin{pmatrix}1&0\\0&1\end{pmatrix}.
\]
Their determinants have opposite signs. The relevant minor of $Q$ is
$(1/6)(1/4)-(1/12)(1/2)=0$, so the signed difference must vanish. The two configurations have equal probability. In each configuration the pairing is completely determined.

\lead{A polynomial consequence}
For any deterministic $h$ by $h$ matrix $Z$, multilinearity in the columns and expansion along the chosen columns of $Y$ give
\[
                 \E_M\det(Z+Y)=\det(Z+H).
\]
Each mixed term is a signed product of a fixed minor of $Z$ with a complementary minor of $Y$, and \eqref{signed} applies separately. Taking $Z$ to be a scalar matrix and changing the sign of $Y$ gives the mean characteristic polynomial. This identity concerns the coefficients of the polynomial. It makes no assertion about the expectations of individually ordered eigenvalues.

\section{Computing with the kernel}

The rule above generates a complete transition table without assigning labels. Start at the zero matrix, choose a cell with probability $K_{ij}$ and increment it. When one edge remains use the margins. Induction on the number of reports proves equality in law with the random observation process, since both start at zero and the conditional laws agree on every reachable state.

\lead{Updating the inverse}
Write $Q=L^{-1}$ and $u_i$ for the $i$th coordinate vector. On choosing cell $ij$ with $s\ge2$,
\begin{equation}\label{update}
  Q' = Q+\frac{Q u_i u_j^{\mathsf T} Q}{1-Q_{ji}} .
\end{equation}
Multiplication on the left by $L-u_i u_j^{\mathsf T}$ verifies the identity. The denominator is positive because an edge of positive probability was chosen. The final forced step does not use this update, since a full table makes the matrix singular. Starting with diagonal $D^{-1}$, the cost of computing every cell probability and updating the inverse is $O(h^2)$ arithmetic operations per step, with $O(h^2)$ storage for the current state and inverse. This is an arithmetic count. Exact rational sampling has additional bit costs. The method is useful for working directly with conditional counts. If the sole aim is an unconditional sample and labels are readily available, shuffling a list of colors is simpler.

\lead{A stopping rule}
Suppose reports stop as soon as one type has appeared $b$ times. Conditional on the entire observed history the same kernel applies, because the stopping decision is determined by the reports. For example, the probability of avoiding a specified set $A$ of edge types in the first $t$ draws can be computed without transition simulation as
\[
  \frac1{\binom nt}
       \sum_{\substack{|M|=t\\m_{ij}=0\ \text{for }ij\in A}} B(M),
       \qquad |M|=\sum_{ij}m_{ij}.
\]
This follows by partitioning the event by the reported count matrix. The number of terms can be large. For statistics depending on a few cells one can instead use binomial inversion on those cells.

\section{Several future reports at once}

There is also a direct rule for the entire unexposed table $U=T-M$ under the same conditioning. Let $A=(a_{ij}^*)$ be a nonnegative integral matrix of total size $t$ with row and column sums $\alpha_i,\gamma_i$. Keep $a_i=n_i-r_i$ and $b_i=n_i-c_i$ for the current unfilled margins. To avoid a full table for the moment, assume $0\le t<s$.

\begin{prop}[Conditional moment]
For a reachable $M$ and feasible additional margins,
\[
 \E\left(\prod_{ij}\binom{U_{ij}}{a_{ij}^*}\ \middle|\ M_e=M\right)
 =
 \frac{\prod_i(a_i)_{\alpha_i}(b_i)_{\gamma_i}}
 {(s-1)_t\prod_{ij}a_{ij}^*!}\det(I-QA),
 \qquad Q=(D-M)^{-1}.
\]
\end{prop}
\begin{proof}
For a full table with a fixed cell count $x$, choosing $m$ old marks and $u$ new marks disjointly can be done in two orders, giving
\[
        \binom xm\binom{x-m}{u}=\binom{x}{m+u}\binom{m+u}m .
\]
Under the conditioning, the original table law is weighted by the number of choices of old marks. Thus the desired expectation is
\[
     \frac{B(M+A)}{B(M)}\prod_{ij}\binom{m_{ij}+a_{ij}^*}{m_{ij}}.
\]
Substitute \eqref{formula}. The determinant quotient equals $\det(I-QA)$ and cancellation of the naming factors yields the formula. When $t=s$ the same ratio of moments still applies, using \eqref{boundary} in its numerator.
\end{proof}

Dividing the conditional expectation by $\binom st$ gives the probability that the next $t$ reports have table $A$ in arbitrary order. The determinant permits a useful reduction when they concern just one row. Suppose $A$ has entries $u_j$ in row $i$ and zeros elsewhere. Then $QA$ has rank at most one, with each column a multiple of column $i$ of $Q$. Expanding by columns leaves only terms of degrees zero and one, so
\[
                      \det(I-QA)=1-\sum_j u_j Q_{ji}.
\]
In particular, for repetitions of a single type $ij$ with $0<t<s$ and $t\le\min(a_i,b_j)$,
\[
     \E\left(\binom{U_{ij}}{t}\ \middle|\ M_e=M\right)
       =\frac{(a_i)_t(b_j)_t}{(s-1)_t\,t!}(1-tQ_{ji}).
\]
The nonnegativity of the left side proves $Q_{ji}\le1/t$ for every such $t$. Equality implies that no compatible completion has $t$ or more remaining edges of that type. For example, with $M=0$ and $n_i<n$ take $i=j$ and $t=n_i$. The factor vanishes, as a cycle visiting another color cannot send every object of color $i$ back to its own color. This also explains why using the partial formula at $t=s$ would give an incorrect boundary rule for a one-color alphabet.

\section{A three-color distribution}

Let $A$ be a set of ordered color pairs and $X=\sum_{ij\in A} T_{ij}$. Expanding $(1+u)^X$ first by the total exponent and then by its summands yields
\[
 H_t=\E\binom Xt=
    \sum_{\substack{|M|=t\\\operatorname{supp}M\subseteq A}} B(M).
\]
Since $\E z^X=\sum_t H_t(z-1)^t$, the exact mass at $k$ equals
\[
                  \sum_{t=k}^n(-1)^{t-k}\binom tk H_t .
\]
This requires only the selected cells, even when the unobserved table has many degrees of freedom.

Take the same $(3,2,2)$ content and three forward types $12,23,31$. For a partial marking with respective counts $a,b,c$, the determinant factor is especially short,
\[
              \frac{\det(D-M)}{\det D}=1-\frac{abc}{12}.
\]
All three counts lie between zero and two. The maximum possible $X$ is at most six by the individual margin constraints. The following table counts labeled cycles out of $720$.
\begin{center}
\begin{tabular}{lrrrrrrr}
\toprule
$k$ &0&1&2&3&4&5&6\\
\midrule
$720\Pr(X=k)$ &48&120&144&216&120&48&24\\
\bottomrule
\end{tabular}
\end{center}
For example, $X=6$ forces $(a,b,c)=(2,2,2)$. The injection product is $(6\cdot2)(2\cdot2)(2\cdot6)=576$, the edge naming divisor is $8$, and the acyclic probability is $1/3$. The single remaining path has exactly one completion, giving $24$ cycles. The first moment from the table is $8/3$, as is also seen by adding $n_i n_j/(n-1)$ over the three distinct-color pairs. The zero column counts cycles using only reverse and same-color transitions. There is no reason for it to have the same size as the last column, because reverse transitions need not occupy all places left by forward ones.

\section{Verification and scope}

The file \texttt{anc/check.py} fixes one label in the first position and enumerates every permutation of the rest. It records a histogram of full transition tables. For each realized table it expands the binomial products in \eqref{moment} over all submatrices. An independent routine evaluates the determinant by its permutation expansion and computes $(n-1)!B(M)$ with integer divisions checked for zero remainder. The comparison includes every matrix with $m_{ij}\le\min(n_i,n_j)$ and $e\le n$, including matrices with impossible margins and disconnected support. The tested contents are
\[
  (1),(5),(2,1),(3,3),(1,1,1),(2,2,1),(3,2,2),(4,2,2).
\]
The reported forward-type distribution comes from direct enumeration. In particular this comparison checks the exceptional formula at full degree, where simply evaluating the determinant would give zero.

A second check enumerates labeled cycles and all proper subsets of their edges. With $n$ objects it uses $(n-1)!(2^n-1)$ pairs. For each missing edge it follows the exposed path backwards from its end to its start. Grouping by the marked count table gives the empirical distribution of $Y$ with exact integer frequencies. The program compares every nonempty square minor with the prediction of Theorem~\ref{minor}, using rational arithmetic. The following counts include minors forced to vanish by empty margins.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Content & Cycle/subset pairs & Tables & Minor tests\\
\midrule
$(1,1,1)$   & 14 & 13 & 247\\
$(1,1,1,1)$ & 90 & 73 & 5\,037\\
$(2,2,1)$   & 744 & 109 & 2\,071\\
$(3,2,2)$   & 91\,440 & 681 & 12\,939\\
\midrule
Total & 92\,288 & 876 & 20\,294\\
\bottomrule
\end{tabular}
\end{center}
In the two-report example the checker finds 288 marked cycles of each sign. The table counts refer to the distinct reachable partial tables for the indicated content. For example, each of the 681 tables in the last row gives $\sum_{k=1}^3\binom3k^2=19$ tests.

The separate Lean 4 file proves a falling factorial identity, cancellation of integer weights under a sign-reversing permutation of a finite list, a unit-slack arithmetic lemma, and the division step for the boundary coefficient. It also verifies that equality of all alternating subset sums forces equality of the top terms, the induction used to recover the minor. The formal lemma uses integer weights. For the finite rational expectations here one can multiply all terms by a common denominator. The construction of the wiring involution, its identification with a determinant and the conditional probability arguments are proved in the text.

The data retained by the kernel have limits. If the observer is told whether two named edges meet at a particular object, a count matrix alone can lose information, as the example following Theorem~\ref{next} illustrates. One extension would ask for a statistic that remains sufficient when the observer also learns the lengths of some exposed paths. Theorem~\ref{minor} determines signed pairing statistics from the counts. It leaves the distribution of unsigned pairings and path lengths to be refined.

\end{document}